\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={When a curve acquires new integral points},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries When a curve acquires new integral points}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct finitely generated extensions of the integers
that preserve existence of integral points on every curve
below a prescribed degree at each fixed affine span.
At the boundary we represent any computably enumerable set
using only integer coefficients.
One missing vanishing order at a common branch gives the
lower bound, and the next two coefficients record an integer
circuit and its input.
On one fixed ring the least undecidable degree for plane
equations is four.
In three and four ring variables we give single equations of
degrees six and four, respectively.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
represented computably enumerable sets by polynomial
equations over the integers. Sun and Xie~\cite{SX}
study how few integer variables suffice. We fix the number
of coordinates and change the ring containing the solutions.
The construction uses only classical DPRM as its source of
undecidability.

For plane cubics the methods of Baker and Coates~\cite{BC79}
and Poulakis and Voskos~\cite{PV79,PVtwo79} decide the
ordinary integer problem. The rings in~\cite[Sections 347--348]{Full56}
allow undecidability already for cubics while preserving
existence on conics. Section 353 of the same manuscript
gives a quartic with polynomial dependence on its input.
Here we prescribe the last degree up to which every curve
of a given span retains the same existence answer.
We also allow all number fields of degree prime to one
specified prime.

The equations here use ordinary integer coefficients. We ask how
small the degree of a curve can be if it has a point over an
extension of \(\Z\) inside \(\Q(S)\) but no integer point.
The degree is that of its projective closure and the span is
the dimension of its affine linear span. Curves in the statement
are geometrically integral. A point over a subring of \(K(S)\)
means a tuple there satisfying the equations of the curve.

\begin{restated}{th:span79}
Fix \(r\ge2,\ N\ge4\) and a prime \(p>2r+N-2\).
There are effective finitely generated domains
\[
 \mathcal O_K\subset A_K\subset B_K=\mathcal O_K[S,1/F(S)]\subset K(S)
\]
with fraction field \(K(S)\), constant ring \(\mathcal O_K\)
and normalisation \(B_K\), for all number fields \(K\) of
degree prime to \(p\). The defining data are common to
these fields. For \(2\le a\le N\) the following hold.
\begin{enumerate}
\item For any affine curve over \(K\) of span \(a\) and degree
less than \(r+a\), existence of a point over \(A_K\) is
equivalent to existence over \(\mathcal O_K\).
\item At degree \(r+a\), for any computably enumerable
\(D\subseteq\mathbb N\), there is an effective family of curves
in \(\mathbb A^a\) of span \(a\), given by equations with
coefficients in \(\Z[e]\). At every \(e\in\mathbb N\) the
normalisation of the curve is \(\mathbb G_m\), there are points
over \(B_\Q\), and there is no point over \(\mathcal O_K\).
There are points over \(A_K\) exactly when \(e\in D\).
All such points lie in \(A_\Q\), and when they exist
they are Zariski dense on the curve.
\end{enumerate}
For \(a=2\) one polynomial of degree \(r+2\) in the two
unknowns suffices.
\end{restated}

For example let \(r=2\). A pole at \(5+(631S)^d=0\)
would require distinct vanishing orders for the independent
coordinates. Figure~\ref{fig:degrees79} records the first
three possible lists. No plane cubic has two such orders
bounded by three. The pair of orders two and four first
appears on a quartic, giving an exact threshold for
integer-coefficient equations on this ring.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=1.6em,row sep=1em]
 {2,4} \arrow[r] \arrow[d] & {2,4,5} \arrow[r] \arrow[d] & {2,4,5,6}\arrow[d]\\
 \delta\ge4 &\delta\ge5&\delta\ge6
\end{tikzcd}
\caption{Minimum orders at the branch for spans two, three
and four. The condition on the next coefficient excludes
order three.}\label{fig:degrees79}
\end{figure}

\begin{restated}{th:small79}
Use \(r=2,\ N=4,\ p=7,\ q=631\) and the universal ring
of Theorem~\ref{th:span79}. Each computably enumerable
subset of \(\mathbb N\) is represented by one integer
polynomial in the input and three unknowns of degree six
in the unknowns, and by another with four unknowns of
degree four in the unknowns. Both work simultaneously
over every ring between \(A_\Q\) and \(A_K\) for
\([K:\Q]\) prime to seven and \(K\) admitting a real embedding. No input admits a point
over \(\mathcal O_K\). At each affirmative input the
Zariski closures of the ring points over \(K(S)\)
have full affine span and are curves of degrees five
and six respectively.
\end{restated}

The real embedding is used in combining equations.
Proposition~\ref{prop:gaussian79} shows why this matters.
For example, with the auxiliary input \(w=0\) the tuple
\[
           (0,1+i,3456+1893i,10368+5679i)
\]
annuls the quartic over \(\Z[i]\), although the last
two terms being squared do not vanish.
The calculation is in \path{verification79/gaussian.py}.
The bounds in the first theorem refer to degrees of
curves. They impose no such general bound for hypersurfaces
of higher dimension.
\section[Preserving integer points up to a prescribed degree]{Preserving integer points up to a prescribed degree}
\label{sec:span79}

The equations here use ordinary integer coefficients. We ask how
small the degree of a curve can be if it has a point over an
extension of \(\Z\) inside \(\Q(S)\) but no integer point.
The degree is that of its projective closure and the span is
the dimension of its affine linear span. Curves in the statement
are geometrically integral. A point over a subring of \(K(S)\)
means a tuple there satisfying the equations of the curve.

\begin{theorem}\label{th:span79}
Fix \(r\ge2,\ N\ge4\) and a prime \(p>2r+N-2\).
There are effective finitely generated domains
\[
 \mathcal O_K\subset A_K\subset B_K=\mathcal O_K[S,1/F(S)]\subset K(S)
\]
with fraction field \(K(S)\), constant ring \(\mathcal O_K\)
and normalisation \(B_K\), for all number fields \(K\) of
degree prime to \(p\). The defining data are common to
these fields. For \(2\le a\le N\) the following hold.
\begin{enumerate}
\item For any affine curve over \(K\) of span \(a\) and degree
less than \(r+a\), existence of a point over \(A_K\) is
equivalent to existence over \(\mathcal O_K\).
\item At degree \(r+a\), for any computably enumerable
\(D\subseteq\mathbb N\), there is an effective family of curves
in \(\mathbb A^a\) of span \(a\), given by equations with
coefficients in \(\Z[e]\). At every \(e\in\mathbb N\) the
normalisation of the curve is \(\mathbb G_m\), there are points
over \(B_\Q\), and there is no point over \(\mathcal O_K\).
There are points over \(A_K\) exactly when \(e\in D\).
All such points lie in \(A_\Q\), and when they exist
they are Zariski dense on the curve.
\end{enumerate}
For \(a=2\) one polynomial of degree \(r+2\) in the two
unknowns suffices.
\end{theorem}

\begin{example}\label{ex:span79}
For \(r=2,\ N=4,\ p=7\), the cutoffs are \(4,5,6\).
The auxiliary prime below can be \(631\), since
\(2^{90}\equiv1\) and \(5^{90}\equiv427\bmod631\).
For a small calculation replace the universal system by
\(n_2^2=n_1\) and prescribe \(n_1=9\). The two possible
leading terms of the parameter minus two are
\(J(1+36T\pm12T^4)\). Squaring the parenthesis and
dividing by two gives coefficient \(36\) at \(T\)
and \(72\) at \(T^8\). The latter must be twice the
former. At input ten it would require \(n_2^2=10\).
The next coefficient of the first unscaled coordinate
at nine has constant term \(11357/4\), and
\(8(11357/4)+4(1/2)=631\cdot36\).
\end{example}

\subsection{The ring and the lower bound}

Fix a finite list of quadratic equations \(Q_j(n)=0\)
in \(m\) integer variables. Here quadratic allows
lower degrees. We specify a universal list at the end.
Choose a prime \(q>5\), \(q\equiv1\bmod p\), with
\[
                2^{(q-1)/p}\equiv1,\qquad
                5^{(q-1)/p}\not\equiv1\pmod q .
\]
Such primes can be found by search. Indeed
\(\Q(\zeta_p,\sqrt[p]{2})\) is unramified at five,
so adjoining \(\sqrt[p]{5}\) gives an extension of
degree \(p\) by Eisenstein at a prime above five.
Both fields are Galois over \(\Q\). Apply Chebotarev
\cite{Cheb51} to the conjugacy class of a nonidentity
element fixing the first field. Its primes away from
\(2,5,p\) have the required properties.

Put \(s_i=(r+2)^{i-1}\) for \(1\le i\le m\).
Choose a power \(d\) of \(p\) above \((r+1)s_m\)
and distinct powers \(d_i>(r+2)d\) of \(p\). Let
\begin{equation}\label{eq:ringdata79}
\begin{aligned}
 T&=qS,\qquad g=5+T^d,\qquad J=g-2,\\
 f_i&=1+2T^{s_i}J+2J^{r+2}T^{d_i-(r+2)d},
       \qquad F=g\prod_{i=1}^m f_i .
\end{aligned}
\end{equation}
The polynomial \(g\) in \(T\) is Eisenstein at five and
the reciprocal of each \(f_i\) is Eisenstein at two.
All are primitive in \(S\), since \(q\ne5\) and \(f_i(0)=1\).
They stay irreducible over every field of degree prime
to \(p\) over \(\Q\). Indeed the degree of a root over
\(\Q\) divides the product of the field degree and the
relative degree of the root.

For integers \(k,n_i\) put \(L=k+4\sum_i n_iT^{s_i}\).
There are rational linear forms \(\lambda_j\) on
polynomials of degree less than \(d\) such that
\[
           \lambda_j(L^r)=k^r Q_j(n/k)
\]
as a homogeneous polynomial identity. The base-\((r+2)\)
digits of a sum of at most \(r\) of the \(s_i\) determine
their multiplicities. Each monomial in the expansion in
\(k,n\) can therefore be recovered by a single coefficient
divided by its nonzero multiplier.

Reduce \(B_K\) in \(K[T]/(J^{r+2})\). Define \(A_K\)
by requiring that the reduction have the following form,
where brackets extract coefficients.
\begin{equation}\label{eq:jet79}
\begin{gathered}
 \gamma+J^r A+J^{r+1}B,\qquad
 \gamma\in K,\quad \deg A,\deg B<d,\\
 \lambda_j(A)=0\quad\text{for every }j,\qquad
          4r[1]B+2r[1]A=q[T]A .
\end{gathered}
\end{equation}
Here \([1]\) denotes the constant term. Monic division
makes these coefficients unique. Since \(2r\ge r+2\),
products of the two positive-order parts vanish in the
quotient. The conditions thus define a subring.
The ideal \(J^{r+2}B_K\) is common to both rings, giving
equality of fraction fields. Multiplicativity of content
at each finite place gives \(B_K\cap K=\mathcal O_K\).

The integral quotient is
\[
 B_K/J^{r+2} B_K
   \simeq \mathcal O_K[1/(2q)][T]/(J^{r+2}).
\]
Indeed \(g\) is a unit and \(J\) is nilpotent there, so
two is a unit. The relation \(J^{r+2}=0\) has constant
coefficient \(3^{r+2}\) in \(S\), with all other coefficients
divisible by \(q\). This makes \(q\) a unit. Conversely
the indicated factors are units modulo \(J\) on the right.
The image of \(A_K\) contains the constants in this
quotient, so the first \((r+2)d\) powers of \(T\), starting
with one, span \(B_K\) over \(A_K\). Normality of \(B_K\)
now gives the normalisation assertion. For effective finite
generation express products of those powers and the algebra
generators of \(B_K\) in the span by division and lifts.
Over the algebra generated by the resulting coefficients
the span is already \(B_K\), by closure under multiplication.
Adjoin \(J^{r+2}\) times the module generators and lifts of
generators of the allowed quotient algebra. The latter come
from the constants and an integral kernel basis of the linear
conditions after clearing denominators, by flatness over \(\Z\).
This gives generators of \(A_K\).

\begin{lemma}\label{lem:poles79}
Let a nonconstant tuple in \(A_K\) have image curve
of span \(a\ge2\) and degree \(\delta\). Suppose that the
normalised projective image has at least two geometric points
at infinity and \(\delta<p\). If one coordinate has a pole
at the irreducible factor \(g\), then \(\delta\ge r+a\).
\end{lemma}
\begin{proof}
The normalised projective image is a projective line over
\(K\), by L\"uroth's theorem. Let \(\mathcal D\) be the
pullback of the hyperplane at infinity to this normalisation.
Its degree is \(\delta\), and the coordinate functions have
poles bounded by \(\mathcal D\). For the splitting field
\(E/K\) of its support the degree \([E:K]\) divides \(\delta!\).
Thus \([E:\Q]\) is prime to \(p\).

Choose as zero of a coordinate \(U\) on the normalisation
a point at infinity reached at a root of \(g\), and as pole
a different point of the support. Pull \(U\) back to the
\(S\)-line. Both \(U\) and \(1/U\) are regular away from
the zeros of \(F\) and infinity. Indeed the tuple is regular
there and its image lies in the affine chart. Irreducibility
over \(E\) gives
\[
             U=Cg^k\prod_i f_i^{n_i},\quad
             C\in E^\times,\quad k>0,\quad n_i\in\Z .
\]
In the quotient modulo \(J^2\) we have
\begin{equation}\label{eq:first79}
     U\equiv u(1+JL/2),\qquad u=C2^k .
\end{equation}
Each of the first \(r+1\) powers of \(L\) is nonzero
modulo \(J\), since their degrees are less than \(d\) and
their constant terms are nonzero. The coordinate functions
on the image are regular at \(U=u\), since the source
at \(J=0\) maps into the affine chart.

Take the space of linear combinations of the coordinate
functions after subtracting their values at \(u\). It has
dimension \(a\), since the kernel consists of combinations
that are constant on the image. By elimination of leading
terms in a local parameter at \(u\), a basis can be chosen
with distinct positive vanishing orders. Each order is
at most \(\delta\) by the bound on poles. If a basis element
starts with \(b(U-u)^j\), \(b\ne0\), for \(j\le r+1\),
its coefficient at \(J^j\) is \(b(u/2)^j L^j\), with
no reduction of its degree in \(T\). Orders below \(r\)
are excluded by \eqref{eq:jet79}. Order \(r+1\) is excluded
as well, since \(A=0\) would force \([1]B=0\), whereas
\(b(u/2)^{r+1}k^{r+1}\ne0\). These tests still hold for
linear combinations over \(E\). The first \(a\) possible
orders are therefore \(r,r+2,\ldots,r+a\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:span79}(i)]
Consider a point over \(A_K\). If all entries are constant
they lie in \(\mathcal O_K\). Otherwise the induced map
dominates the given curve. If no coordinate has a pole at
\(g\), all entries belong to \(\mathcal O_K[S,1/\prod_i f_i]\).
Indeed, after cancelling powers of \(g\) in \(K[S]\), the
remaining numerators are integral by primitivity at every
place, or by Gauss's lemma locally. At \(S=0\) all \(f_i\)
are one, giving the desired integral point. When there are
at least two geometric points at infinity this handles every
case, by Lemma~\ref{lem:poles79} and \(\delta<r+a<p\).

For one point at infinity choose a \(K\)-coordinate on
the normalised projective line with that point as pole.
Its pullback lies in \(K[S,1/F]\). Scaling by a nonzero
integer gives \(v\in B_K\), and the original coordinates
are \(h_j(v)/M\) with \(h_j\in\mathcal O_K[Z]\) and
\(M>0\) integral. There is some \(b\in\mathcal O_K\)
with every \(h_j(b)\) divisible by \(M\). To see this,
work locally at a prime power dividing \(M\), with
uniformiser \(\varpi\). If every polynomial vanishes
identically after reduction, divide all by \(\varpi\)
and lower the precision by one. Otherwise the reduction
of \(v\) in the rational function field over the residue
field is algebraic over the latter, hence belongs to it.
Lifting the residue to \(b_0\), write \(v=b_0+\varpi v_1\)
in the localised polynomial algebra with \(F\) inverted.
Apply the same argument to \(h_j(b_0+\varpi Z)/\varpi\).
This proves the local claim by induction. Combine residues
by the Chinese remainder theorem. Evaluation at \(b\)
gives the point, since the parametrisation satisfies the
curve equations identically. Inclusion proves the converse.
\end{proof}

\subsection{Curves attaining the bound}

Take an integer input \(w\), set \(c=qw\), and let
\(\alpha,\beta\) be the least nonnegative residues of
\(3^r/5,3^{r+2}/5\) modulo \(q\). Write
\(X=\alpha+qx,\ Y=\beta+qy\). Start with the following
parametrisation, including the extra coordinates only
when \(a\ge3\):
\begin{equation}\label{eq:param79}
 t=U-2,\qquad X=\frac{t^r(1+ct)}{U},\qquad
 Y=\frac{t^{r+2}}U,\qquad
 Z_j=\frac{t^{r+j}}U\quad(3\le j\le a).
\end{equation}
For the first two coordinates alone the equation is
\begin{equation}\label{eq:plane79}
   \operatorname{Res}_U(t^{r+2}-YU,\ t^r(1+ct)-XU)=0 .
\end{equation}
Use the determinant of multiplication by the second
polynomial modulo the monic first polynomial, including at
\(c=0\). The resultant is nonzero since for fixed \(Y\)
there are only finitely many possible \(X\).

We give the parameter recovery in detail. Modulo \(q\)
the two polynomials have just \(U=5\) as common root
over an algebraic closure. In fact \(U=0\) and \(t=0\)
are impossible. Division gives \(t^2=9\), and \(t=-3\)
would give \(5(-1)^{r+1}=1\bmod q\), impossible for
\(q>5\). The common factor is simple since the derivative
of \(t^2-9\) is nonzero there. Thus a minor of size \(r+1\)
in the multiplication matrix is a unit modulo \(q\).
At any solution in \(B_K\) the same minor is nonzero,
since \(q\) is a nonunit there. Over the fraction field
the nullity is the degree of the gcd by Euclidean division.
The common root is therefore unique and belongs to \(K(S)\).
Monicity and normality give \(U\in B_K\), and the constant
term of the first polynomial gives \(2^{r+2}/U\in B_K\).
A B\'ezout identity for the reduced polynomials then gives
\[
                         U\equiv5\pmod {q B_K}.
\]

The minor also proves generic birationality at each integer
input, by evaluating at \(U=5\) over \(\Q\) before reduction.
The coordinate algebra over \(\Q\) has integral extension
\(\Q[U,U^{-1}]\) by the two integrality formulas above.
Thus the image is closed and has the stated normalisation.
A general affine linear combination in \eqref{eq:param79}
has pole orders \(1,r+a-1\) at zero and infinity, with
no other poles. This gives degree \(r+a\), and the distinct
orders at \(t=0\) of the unshifted functions give span \(a\).
In the plane the resultant is a product of \(r+2\)
linear factors in \(X\) at fixed \(Y\), with nonzero leading
coefficient since their slopes are the negatives of the roots
of the first polynomial. This gives \(X\)-degree \(r+2\).
Every geometric zero belongs to the parametrised image.
Consequently the resultant is a constant times the irreducible
equation of the curve, as that equation has degree \(r+2\)
and \(X\)-degree \(r+2\) by the degree of the map to \(Y\).

For more coordinates take the coefficients in a new indeterminate
\(V\) of the same resultant with second entry replaced by
\[
          t^r(1+ct)-XU+
             \sum_{j=3}^a V^{j-2}(t^{r+j}-Z_j U).
\]
Over an algebraic closure this product is identically zero
in \(V\) precisely when some root of the first polynomial
annuls all the coefficients of the second. This gives
equations for the reduced curve uniformly in \(w\).

\begin{proof}[Proof of Theorem~\ref{th:span79}(ii)]
Consider the first two coordinates of a point over \(A_K\).
By factorisation, the recovered parameter has the form
\[
 U=Cg^k\prod_i f_i^{n_i},\qquad C,\ 2^{r+2}/C\in\mathcal O_K,
                   \qquad C5^k\equiv5\bmod q\mathcal O_K .
\]
Here the factorisation follows from \(U,2^{r+2}/U\in B_K\),
and the congruence uses \(B_K/qB_K=(\mathcal O_K/q\mathcal O_K)[S]\).
The norm of \(C\) is a signed power of two. Taking norms
modulo \(q\) and raising to \((q-1)/p\) shows
\(p\mid(k-1)[K:\Q]\), since the sign is a \(p\)-th
power. Thus \(k\equiv1\bmod p\), in particular \(k\ne0\).

Use \eqref{eq:first79} with \(u=C2^k\). The first-order
term of \(Y\) must vanish, so
\[
          (u-2)^{r+1}((r+1)u+2)=0.
\]
In either case \(C\) is rational, hence \(C=\pm 2^b\)
with \(0\le b\le r+2\). Thus
\[
           1-v_2(r+1)-(r+2)\le k\le1 .
\]
As \(p>r+2+v_2(r+1)\), we have \(k=1\).
The possibility \(u=-2/(r+1)\) would give
\(C=-1/(r+1)\), which is not integral. Thus \(C=1\)
and \(u=2\). In particular no constant solution is possible.

Expand \(t=JL+J^2 M\bmod J^3\), where
\(\deg M\le2s_m\) and \([1]M=0\). Indeed the second
coefficient arises from two linear terms in the \(f_i\)
or one such term and the \(J\) in \(g=2+J\), also for
negative exponents by binomial expansion. All terms through
the required order have degree below \(d\) in \(T\) once
the powers of \(J\) have been separated. In \eqref{eq:jet79}
the first coordinate \(X\) therefore has coefficients
\[
 A=L^r/2,\qquad
 B=\tfrac r2 L^{r-1}M+(c/2-1/4)L^{r+1}.
\]
The other unshifted coordinates vanish modulo \(J^{r+2}\).
In particular
\[
             [1]A=1/2,\quad [T]A=2r n_1,\quad
             [1]B=qw/2-1/4 .
\]
Testing \eqref{eq:jet79} on \(X,Y\) is equivalent to
testing it on \(x,y\), since the shifts are constant and
the test is over \(K\). We obtain exactly \(Q_j(n)=0\)
and \(n_1=w\).

Conversely any such vector gives \(U=g\prod_i f_i^{n_i}\),
a unit in \(B_\Q\) congruent to five modulo \(q\).
Thus the shifted coordinates \(x,y\) belong to \(B_\Q\)
and the calculation puts all coordinates in \(A_\Q\).
This is a bijection by uniqueness of the recovered parameter
and its factorisation. Already \(U=g\) works over \(B_\Q\)
for every integer \(w\).

Finally take a fixed quadratic system representing
\(\{(i+e)^2+i:e\in W_i,\ i,e\in\mathbb N\}\) in its first
slot, where \(W_i\) enumerate the computably enumerable sets.
Use Davis--Putnam--Robinson--Matiyasevich~\cite{DPR,Mat},
four squares for nonnegative variables and separate slots
for the outputs of addition and multiplication. Append a free
slot. The integer part of the square root recovers \(i+e\),
hence the pair. For \(D=W_i\) use \(w=(i+e)^2+i\).
The free slot gives infinitely many distinct points at every
affirmative input, proving density.
\end{proof}

\begin{corollary}\label{cor:plane79}
For every prescribed \(D_0\ge4\) one can choose a single
ring \(A_\Q\) as above such that bivariate equations of
degree less than \(D_0\) over \(\Z\) have exactly the same
existence answers over \(A_\Q\) and over \(\Z\).
At degree \(D_0\) the problem over \(A_\Q\) is computably
enumerable complete. For \(D_0=4\) this gives the exact
least degree of undecidability on this ring with integer
coefficients.
\end{corollary}
\begin{proof}
Use \(r=D_0-2\). A nonconstant tuple on a nonzero
plane equation has a geometrically integral image curve
over \(\Q\), since the function field lies in \(\Q(S)\).
Its degree is at most the degree of the equation.
For a line the one-point-at-infinity argument applies,
and otherwise use Theorem~\ref{th:span79}. Constant tuples
and the zero polynomial cause no difficulty. Membership
in the computably enumerable class follows by enumerating
tuples of polynomial expressions in the ring generators.

For the last assertion factor the plane equation. Conjugate
components without a rational defining equation can contribute
ordinary rational points only in their finite intersections,
which can be computed by elimination. A geometrically integral
component of degree at most three has genus zero or one.
The algorithms of Poulakis and Voskos~\cite{PV79,PVtwo79}
decide integral points in genus zero and the bounds of
Baker and Coates~\cite{BC79} give the genus-one case.
No decidability result for larger degrees over \(\Z\)
is needed for the first assertion.
\end{proof}

\subsection{Three and four unknowns with integer coefficients}

\begin{theorem}\label{th:small79}
Use \(r=2,\ N=4,\ p=7,\ q=631\) and the universal ring
of Theorem~\ref{th:span79}. Each computably enumerable
subset of \(\mathbb N\) is represented by one integer
polynomial in the input and three unknowns of degree six
in the unknowns, and by another with four unknowns of
degree four in the unknowns. Both work simultaneously
over every ring between \(A_\Q\) and \(A_K\) for
\([K:\Q]\) prime to seven and \(K\) admitting a real embedding. No input admits a point
over \(\mathcal O_K\). At each affirmative input the
Zariski closures of the ring points over \(K(S)\)
have full affine span and are curves of degrees five
and six respectively.
\end{theorem}
\begin{proof}
Take \(w\) as in Theorem~\ref{th:span79}, \(c=631w\),
\(X=128+631x,\ Y=521+631y\). Put
\begin{equation}\label{eq:H79}
               H=2XY+(1-2c)(XZ-cY^2).
\end{equation}
For four unknowns use \(x,y,Z,W\) and the equation
\begin{equation}\label{eq:four79}
      (YW-Z^2)^2+(XW-Y^2-cYZ)^2+(W-H)^2=0 .
\end{equation}
For three unknowns use \(x,y,Z\) and
\begin{equation}\label{eq:three79}
            (YH-Z^2)^2+(XH-Y^2-cYZ)^2=0 .
\end{equation}
The latter substitutes \(W=H\), so the fourth coordinate
is uniquely determined. Every solution over the indicated
rings annihilates all summands because the real embedding of
\(K\) makes its rational function field formally real.

Since \(Y=0\) would force a nonintegral rational constant,
we may set \(t=Z/Y\). Then \(W=t^2Y\) and
\(Xt^2=(1+ct)Y\), so \(t\ne0\). Substitution in
\eqref{eq:H79} gives
\[
           t^2Y=H=\frac{(t+2)Y^2}{t^2}.
\]
Hence \(t+2\ne0\) and \(Y=t^4/(t+2)\).
These are precisely \eqref{eq:param79} with
\(Z=t^5/U,\ W=t^6/U\). Conversely substitution gives
all three identities. Thus the closures of the solution
sets follow from Theorem~\ref{th:span79}, including in
three variables by forgetting \(W\). The assertion concerns
closures of ring points. Over an algebraic closure the
single polynomial equations define hypersurfaces.
\end{proof}

For example at \(w=9,\ U=5\) the unscaled values are
\[
 X=9(1+27q)/5,\qquad Y=81/5,\qquad
 Z=243/5,\qquad W=729/5 .
\]
These fractions illustrate the identities over \(\Q\). Actual solutions use a nonconstant \(U\).
The script \path{checks/check_span79.py} checks the two
identities and the coefficient calculations for small inputs.
The ordinary three- and four-integer problems remain open
in this argument. In fact the displayed equations have
no ordinary integer solutions even on affirmative inputs.

\begin{proposition}\label{prop:gaussian79}
The sum in \eqref{eq:four79} vanishes over the Gaussian
integers at every input. For an arbitrary finite list of
the number fields in Theorem~\ref{th:span79} with \(p=7\),
one can choose a common replacement for the sums of squares
in Theorem~\ref{th:small79} with the same degree bounds.
For the whole class at once, degrees at most \(21\) in
three and \(14\) in four variables suffice.
\end{proposition}
\begin{proof}
To see the failure choose \(t\in\Z[i]\) congruent to
three modulo \(631\) and to \(-i(1-2c)\) modulo \(1+ic\).
The moduli are coprime since \(631\mid c\).
Put
\[
 A=t^2+i(2+(1-2c)t),\qquad B=1+ct+i(1-2c)c.
\]
Then \(c^2A-(ct-1)B=1+ic\) and \(B\equiv1\bmod(1+ic)\).
Thus \(A,B\) are coprime. Solve \(AX-BY=it^2\) with
\(X=128+631x,\ Y=521+631y\). Indeed
\[
         9i-128(9+5i)+521=-631(1+i),
\]
so after substitution and division by \(631\) this is
an integral linear equation with coprime coefficients.
Set \(Z=tY,\ W=t^2Y\). The first expression squared in
\eqref{eq:four79} vanishes, and the second is \(i\)
times the third.

For a finite list choose an odd rational prime \(\ell\)
splitting completely in the compositum, and an integer \(b\)
nonsquare modulo \(\ell\). Use the first two or three
entries of the diagonal form \(\langle1,-b,-\ell\rangle\).
This form is anisotropic over \(\Q_\ell\), by reducing a
primitive zero modulo \(\ell\) and then dividing by \(\ell\).
It is therefore anisotropic over each listed field, and over
its rational function field by specialisation away from finitely
many zeros and poles. Consequently the replacements enforce
the same simultaneous equations. For the infinite class
take \(\theta=\sqrt[7]{2}\). Use the rational norm of
\(R_1+\theta R_2+\theta^2 R_3\) from \(\Q(\theta)\), where
\(R_j\) are the expressions being squared and a missing
expression is zero. This is an integer form of degree seven.
The minimal polynomial stays irreducible over every indicated
field and after adjoining \(S\), so the norm vanishes precisely
when all \(R_j\) vanish. This proves the degree bounds.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}